\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=157mm,textheight=246mm,centering,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,linktoc=all,linkcolor=red!82!black,citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{question}{Question}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Frac}{Frac}
\allowdisplaybreaks[2]
\title[Upper cluster algebras without strongly positive bases]{Upper cluster algebras without strongly positive bases}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{January 1, 2027}
\hypersetup{pdftitle={Upper cluster algebras without strongly positive bases},pdfauthor={Qiyue Tang}}
\begin{document}
\begin{abstract}
In each rank at least five we construct a connected coefficient-free upper
cluster algebra without a strongly positive basis. Freezing one variable
without inverting it gives an example of rank four. In both cases the
elements with nonnegative Laurent expansion in a single specified cluster
fail to span the algebra. We also reduce the existence problem for arbitrary
semifield coefficients to geometric type with invertible frozen variables.
\end{abstract}
\maketitle
\vspace{-1.6em}
{\small\tableofcontents}
\vspace{-0.9em}

\section{Introduction}
\subsection{Strong positivity}
Each cluster gives Laurent coordinates on a common rational function
field. The ordinary cluster algebra $\A$ is generated by the cluster variables.
The upper cluster algebra $\U$ is the intersection of the Laurent rings
\cite{FZI,BFZ}. The Laurent phenomenon gives $\A\subseteq\U$.
We ask whether the monomials in the individual clusters can be completed
to a basis of $\U$ with nonnegative multiplication constants.

For $\A$ this question occurs as the Strong Positivity Conjecture in
Fomin's April 2012 Paris lectures \cite[Conjecture~6]{Fo}, in the work of Fomin and
Pylyavskyy on tensor diagrams \cite[Conjecture~9.10]{FP}, and in
Williams's survey \cite[Conjecture~2.32]{W}. The latter two preprints
appeared in October and December 2012, respectively. All three
formulations ask for an additive basis. The distinction between a prescribed basis and an
arbitrary one already arises for tensor diagrams. Fomin and Pylyavskyy
exhibited negative structure constants in a web basis
\cite[Proposition~9.11]{FP}. In \cite[Theorem~1.1]{Tang} we constructed
coefficient-free examples in every rank at least four for which $\A$
admits no strongly positive basis. Passing to $\U$ allows additional
summands in the expansion of a product.

The question is closely related to Laurent positivity. Multiplying a
basis element by a cluster monomial to clear its denominators shows that
strong positivity forces every basis element to be Laurent nonnegative
in every cluster \cite[\S9]{FP}. For cluster variables this positivity
was proved by Lee and Schiffler \cite{LS} in the skew-symmetric case and
by Gross, Hacking, Keel and Kontsevich \cite[Corollary~0.4]{GHKK}
in the skew-symmetrizable case. The separation formula
\cite[Theorem~3.7]{FZIV} allows arbitrary semifield coefficients.

For connected coefficient-free rank-two algebras of finite and
affine type, Sherman and Zelevinsky \cite{SZ} constructed canonical
bases over $\Z$. The elements Laurent nonnegative in every cluster
form exactly the nonnegative integral span of the basis. This set
is closed under multiplication.
Lee, Li and Zelevinsky \cite{LLZ} constructed the greedy basis in
connected coefficient-free rank two. Cheung, Gross, Muller, Musiker, Rupel,
Stella and Williams \cite{CG} identified it with the theta basis.
In higher rank the algebra spanned by theta functions is central to the
question. For principal coefficients the construction of
\cite[Theorem~0.3]{GHKK} gives an algebra with a positive theta basis
and inclusions
\[
             \A\ \subseteq\ \operatorname{mid}\ \subseteq\ \U
\]
over $\C$. In the examples below the elements of $\U$ Laurent
nonnegative in a single specified chart span a proper submodule.

\subsection{Results}
Throughout $k=\Z$ or $\C$, with $k_+=\N$ or $\mathbb R_{\geq0}$,
respectively, and $0\in\N$. For a coefficient ring $R$ write $R_+$
for the elements whose coefficients in the monomial basis belong to
$k_+$. A \emph{strongly positive basis} of $\U$ is an $R$-module basis
containing all cluster monomials, including $1$, with structure
constants in $R_+$. A cluster monomial is a product of nonnegative powers of the
mutable variables of a single cluster. Rank counts mutable variables.
An element is \emph{Laurent nonnegative} in a given cluster if its
Laurent coefficients there belong to $R_+$.

For each even integer $K\geq22$, take the skew-symmetric matrix
in the order $a,b,c,d,y$
\begin{equation}\label{matrix}
 B_K=\begin{pmatrix}
 0&2&0&-2&4\\
 -2&0&-6&2&K\\
 0&6&0&-6&0\\
 2&-2&6&0&-K-2\\
 -4&-K&0&K+2&0
 \end{pmatrix}.
\end{equation}
Write $\mu_a$ for the cluster obtained by mutating the initial seed at $a$.

\begin{theorem}[Coefficient-free examples]\label{thm:free}
For $n\geq5$, extend $B_K$ by a path
$y=t_0,t_1,\ldots,t_{n-5}$, with $b_{t_{i-1},t_i}=-2$ for $i\geq1$
and the opposite entries determined by skew-symmetry. All other new
entries are zero. The resulting connected coefficient-free upper
cluster algebra has no strongly positive basis. Its elements Laurent
nonnegative in $\mu_a$ do not span it over $k$.
\end{theorem}

\begin{theorem}[One frozen variable]\label{thm:frozen}
Delete the last column of $B_K$ and take $R=k[y]$, with $y$ frozen.
The resulting rank-four upper cluster algebra has no strongly positive
basis. Its elements Laurent nonnegative in $\mu_a$ do not span it
over $k[y]$.
\end{theorem}

For a skew-symmetrizable $n\times n$ matrix $B$ and initial coefficients
$p=(p_1,\ldots,p_n)$ in a semifield $\PP$, put
\[
 L(B,p)=\{v\in\Z^n\mid Bv=0,\ \textstyle\prod_i p_i^{v_i}=1\}.
\]
Here $R=k[\PP]$ is the group ring of the multiplicative group. A
sublattice $L$ of $\Z^n$ is saturated if $\Z^n/L$ is torsion-free.

\begin{theorem}[Change of coefficients]\label{thm:coeff}
Fix $B$. The upper cluster algebra has a strongly positive basis for
every choice of semifield coefficients if and only if it has one for
every geometric choice with invertible frozen variables.

More precisely, fix a saturated $L\subseteq\ker_{\Z}B$.
The following assertions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] Every semifield system with $L(B,p)=L$ gives an
upper cluster algebra admitting a strongly positive basis.
\item[\textup{(ii)}] Such a basis exists for the geometric system on
$\Z^n/L$ with initial coefficients the images of the standard basis,
using tropical addition in any fixed basis of this free abelian group.
\end{enumerate}
For $L=0$ the standard basis gives principal coefficients.
\end{theorem}

In rank five, mutation at $y$ bounds the pole order along each
$y$-line by the width of its support (Section~\ref{lines}).
In Theorem~\ref{thm:frozen} the polynomial coefficient ring
forces the order at $y=0$ to be nonnegative. Inverting $y$ removes
this restriction.

\subsection{The obstruction}
Let $q=6(K+1)$. The coefficient of
\[
                       a^{-1}b^{-6}c^{-1}d^6y^{q-6}
\]
in the initial cluster defines a linear functional in rank five.
We construct an element on which it is $1$. We then show that it
vanishes on every element Laurent nonnegative in $\mu_a$.
The two calculations use the same pair of mutations, at $b$ and $d$.
After rescaling by monomials the two exchanges take the form
$zz'=1+w^2$, $ww'=1+z^2$ of the Kronecker quiver. Their common invariant gives the required
element. Once the support has been bounded, divisibility at $b$ and
$d$ forces a low-degree part of an arbitrary element to be a polynomial
in that invariant.
Its symmetry and divisibility at $c$ force the coefficient of
$a^{-1}b^{-4}c^{-1}d^4y^{q-2}$ to vanish. Nonnegativity after mutation
at $a$ then forces the desired coefficient to vanish.

\section{Laurent rings and adjacent clusters}\label{sec:charts}
We use column mutation. For geometric type write $\widetilde B=(b_{ij})$
for an integer matrix whose first $n$ rows form the exchange matrix
$B$. Thus $DB$ is skew-symmetric for some positive diagonal matrix $D$.
Write $x_1,\ldots,x_m$ for the variables indexing its rows.
The first $n$ are mutable and the rest frozen. They are initially
algebraically independent over $\Frac(k)$. Two mutable vertices
$i,j$ are adjacent if $b_{ij}\ne0$.
Put $[u]_+=\max(u,0)$. Mutation at a mutable index $i$ fixes the
other variables and replaces $x_i$ by $x_i'$ where
\begin{equation}\label{ex}
 x_i x_i'=E_i=\prod_j x_j^{[b_{ji}]_+}+\prod_j x_j^{[-b_{ji}]_+}.
\end{equation}
The products include frozen variables. The new entries are
\begin{equation}\label{mut}
 b'_{jl}=
 \begin{cases}
 -b_{jl}&j=i\ \text{or}\ l=i,\\
 b_{jl}+[b_{ji}]_+[b_{il}]_+-[-b_{ji}]_+[-b_{il}]_+&\text{otherwise}.
 \end{cases}
\end{equation}
The coefficient ring $R$ is generated over $k$ by the frozen variables
and the inverses of those designated invertible. With no frozen
variables $R=k$. For a seed $t$ reached by any finite mutation sequence
write
\[
 \mathcal L_t=R[x_{1;t}^{\pm1},\ldots,x_{n;t}^{\pm1}],
 \qquad \U=\bigcap_t\mathcal L_t .
\]
The intersection is in the initial rational function field. We call
$\mathcal L_t$ the Laurent ring of the chart $t$.

\begin{lemma}\label{positive}
Every member of a strongly positive basis is Laurent nonnegative
in each chart.
\end{lemma}
\begin{proof}
For a basis element $u$, choose a monomial $m$ of the given cluster
so that $mu$ is a polynomial in that cluster over $R$. Its distinct
monomials are basis elements. Its polynomial coefficients are therefore
the structure constants for $m$ and $u$. Dividing by $m$ proves the claim.
\end{proof}

\subsection{Divisibility on a line}\label{lines}
Work first with $R=k$. For $g$ Laurent in the initial chart, write
$g=\sum_r x_i^r g_r$ with $g_r$ Laurent in the other variables.
Substitution gives $\sum_r (x_i')^{-r}E_i^r g_r$. Thus $g$ is
Laurent in the adjacent chart if and only if
\begin{equation}\label{div}
                  E_i^{-r}\mid g_r\qquad(r<0).
\end{equation}
Suppose the column $\beta_i=B_{\bullet i}$ is nonzero.
Up to a monomial, $E_i$ is $1+x^{\beta_i}$, where
$x^\beta=\prod_j x_j^{\beta_j}$. At fixed $r$ we can test
\eqref{div} separately on each coset of $\Z\beta_i$, called an
$i$-line. Indeed multiplication by $(1+x^{\beta_i})^d$ preserves
each coset. On a line, removing one monomial gives an ordinary
Laurent polynomial in $x^{\beta_i}$. Its width, the difference of the
largest and smallest exponents, is additive under products of nonzero
polynomials. Hence an occupied line with $r<0$ has width at least $-r$,
measured in full column steps.

We will retain only terms in a translate of a sublattice containing
all columns. This selects whole lines and preserves every adjacent
test. It also preserves nonnegativity in the adjacent chart. Indeed
the reversal of $r$ separates distinct slices and for a fixed $r$
the monomial factor of $E_i^r$ translates all cosets by the same
vector. Thus the selected lines in that chart are disjoint from all
discarded lines.

\subsection{A local calculation}
We give the case of upper-bound invariance \cite[Corollary~1.7]{BFZ}
used below. Call a matrix even if every entry is even.

\begin{lemma}\label{star}
Let $B$ be even and skew-symmetric, with no frozen variables.
Suppose that in every seed the exchange binomials of vertices $i\ne j$ with $b_{ij}=0$ are relatively prime in the Laurent ring. An element Laurent
in the initial cluster and in each of its neighbours belongs to $\U$.
\end{lemma}
\begin{proof}
It suffices to pass from one cluster and its neighbours to a neighbouring
cluster and all of its neighbours. Write $x,y$ for the two successive
directions, with $x\ne y$, and $R_0$ for the Laurent ring over $k$
in the remaining variables. Put
\[
 x'=P(y)/x,\qquad y'=Q(x)/y,\qquad y''=S(x')/y,
\]
where $y''$ is obtained after first mutating $x$. In the factorial ring
$D_0=R_0[(x')^{\pm1},(y'')^{\pm1}]$ the element under consideration
belongs to $D_0[S^{-1}]$, by Laurentness in $(x',y)$. For each
irreducible $\pi$ dividing $S$ we show that $x,y'$ are units in
$(D_0)_{(\pi)}$. Laurentness in $(x,y')$ then excludes every possible
factor of the denominator, with its full multiplicity.

If $b_{xy}=0$, then $S=Q\in R_0$, $y'=y''$ and $x=P/x'$.
Coprimality of $P,Q$ suffices, since prime factors of $Q$ in $R_0$ remain prime upon adjoining Laurent variables. Otherwise put
$d=|b_{xy}|\geq2$ and $\varepsilon=\operatorname{sgn}(b_{xy})$.
Write $P=u+vy^d$ and $Q=rx^d+s$ with $u,v,r,s$ monomials in $R_0$.
At a remaining row $j$ the exponents in $u,r,s$ are
$[\varepsilon b_{jx}]_+,[\varepsilon b_{jy}]_+,[-\varepsilon b_{jy}]_+$.
Since $\varepsilon b'_{jy}=\varepsilon b_{jy}+d[\varepsilon b_{jx}]_+$
and $\varepsilon b'_{xy}=-d$, the ratio of the terms of $S$ in the
corresponding order is $ru^d/(s(x')^d)$. Hence
$ru^d+s(x')^d=\lambda S$ for a monomial unit $\lambda\in R_0$.
Now
\[
 x=\frac{P(S/y'')}{x'},\qquad
 y'=\frac{y''}{(x')^d}
       \left(\lambda+r\frac{P(S/y'')^d-u^d}{S}\right).
\]
The numerator in the fraction inside the parentheses is divisible
by $S^d$. Modulo $\pi$ the two expressions reduce to $u/x'$ and
$\lambda y''/(x')^d$, respectively. Both are units. This proves the
two-step assertion, and iteration proves the lemma.
\end{proof}

\section{An element of the upper cluster algebra}\label{sec:element}
\subsection{The kernel under mutation}
For odd $n=5+2l$ the matrix in Theorem~\ref{thm:free} has kernel
spanned by
\[
              \rho=(3,6,1,6,0,\ldots,0)^t.
\]
Indeed the first five rows applied to $\rho$ give
$12-12,\ -6-6+12,\ 36-36,\ 6-12+6,\ -12-6K+6(K+2)$,
and all added rows give zero. Deleting row and column $d$ in
\eqref{matrix} gives determinant
$(2\cdot0-0\cdot K+4\cdot(-6))^2=576$.
In the corresponding larger minor, expansion at the two ends of the
last edge, first along the last row and then along the column of
the last vertex, removes two vertices and gives a factor $4$.
The determinant is $576\cdot4^l$.

\begin{lemma}\label{radical}
In each seed of this odd-rank pattern the kernel is generated by a
vector positive on the first four positions and nonnegative elsewhere.
\end{lemma}
\begin{proof}
For a current matrix $B$ let $F$ be the identity with row $i$
replaced by the row having $-1$ in position $i$ and $[b_{ij}]_+$
elsewhere. Then $F^2=I$ and $B'=F^tBF$. Indeed the change at $j,k\ne i$
is $[b_{ij}]_+b_{ik}+b_{ji}[b_{ik}]_+$, as in \eqref{mut}.
Thus mutation transports a kernel generator $v$ to $Fv$, changing
only $v_i$, by
\begin{equation}\label{transport}
 v_i'+v_i=\sum_j[b_{ij}]_+v_j=\sum_j[-b_{ij}]_+v_j .
\end{equation}
The equality follows from $Bv=0$. In particular the operation on
pairs $(B,v)$ is involutive. For $\rho$ the possible increments
$v_i'-v_i$ in the initial seed are
\[
                      6,\ 0,\ 34,\ 0,\ 6(K+2),\ 0,\ldots,0 .
\]

Take a shortest mutation sequence to any reachable pair.
Suppose there is a first strict decrease, at $i$. Until then the
entries of the vector are nonnegative. Evenness persists by \eqref{mut},
so the common sum in \eqref{transport} is at least $2v_j$ for each
neighbour $j$ of $i$. At a weak increase the new entry is at least
every neighbouring entry. At a strict decrease the old entry is
strictly greater than every neighbouring entry.

Look back to the previous mutation at $i$, or to the start if there
was none. Among the intervening steps take the last mutation at a
vertex $j$ adjacent to $i$ at the time of that step. It leaves
$v_j\geq v_i$ and the edge $ij$ nonzero. Subsequent steps before
the decrease leave row $i$ fixed since they are at vertices
nonadjacent to $i$. Thus $j$ cannot be mutated again there and
$v_j\geq v_i$ persists, a contradiction.
If there is no such step, all intervening mutations commute with
mutation at $i$. Indeed for $b_{ij}=0$ the two rows used in the
updates at $i,j$ are unchanged by mutation at the other vertex, and
the two corrections in \eqref{mut} add independently. The same holds
in \eqref{transport}. Hence two occurrences of $i$ cancel, contradicting
minimality, or the decrease was possible initially. Both cases are excluded.
\end{proof}

A zero column or two proportional columns would give a nonzero kernel
vector supported on at most two positions. Lemma~\ref{radical}
excludes this. Each exchange binomial has a Newton segment parallel to
its column. The binomials are therefore pairwise coprime.
Indeed the Newton polytope (the convex hull of the exponent vectors)
of a product is the Minkowski sum of those of its factors. The leading
forms for every linear functional have nonzero product, so the maxima
add. A common factor of binomials with nonparallel segments must then
have a point as Newton polytope. Such a factor is a monomial times a
scalar, and the coefficients $1$ force the scalar to be a unit.
Lemma~\ref{star} now applies.

\subsection{The calculation in five variables}
Set
\begin{equation}\label{norm}
 e=ac^3y^{-K/2},\qquad z=yb/e,\qquad w=d/e,\qquad
 T=z/w,\qquad M=\frac{1+z^2+w^2}{zw}.
\end{equation}
With $q=6(K+1)$ define
\begin{equation}\label{witness}
 f=\frac{y^q}{ac}\bigl(M^6-6M^4+9M^2-2+y^6+y^{-6}\bigr).
\end{equation}

\begin{proposition}\label{member}
The element $f$ belongs to every upper cluster algebra in
Theorems~\ref{thm:free} and~\ref{thm:frozen}.
\end{proposition}
\begin{proof}
First take odd $n$. The four exchanges at $a,b,c,d$ are
\begin{equation}\label{four}
\begin{aligned}
 aa'&=d^2+b^2y^4, & bb'&=a^2c^6+d^2y^K,\\
 cc'&=d^6+b^6, & dd'&=a^2c^6+b^2y^{K+2}.
\end{aligned}
\end{equation}
In the $b$-chart, $(1+w^2)/z=b'/(ey^{K+1})$.
In the $d$-chart, $(1+z^2)/w=d'/(ey^K)$.
Replacing $z$ by $(1+w^2)/z$ fixes $M$, since
$wM=z+(1+w^2)/z$. Interchanging $z,w$ proves the other invariance.
This gives the two Laurent expansions of $f$.

Write
\[
 M=T+T^{-1}+J,\qquad T=yb/d,\qquad
 J=\frac1{zw}=\frac{a^2c^6}{bd\,y^{K+1}} .
\]
All powers of $y$ in $f$ are nonnegative, since the least exponent
in $M$ is $-K-1$ and $q=6(K+1)$. Thus substitution for $y$ introduces
no denominator other than a power of $y'$. The extra path variables
are absent from $f$.

Every term using $J$ has nonnegative exponents of $a$ and $c$.
The remaining terms have exponents $-1,-1$. For $u=T+T^{-1}$,
\[
 u^6-6u^4+9u^2-2=(u^3-3u)^2-2=(T^3+T^{-3})^2-2=T^6+T^{-6}.
\]
After removing $y^q/(ac)$, the remaining part is therefore
\begin{equation}\label{factor}
 P(T,y)=T^{-6}+T^6+y^6+y^{-6}
       =T^{-6}(1+y^6T^6)(1+y^{-6}T^6).
\end{equation}
The exchanges at $a,c$ are $d^2(1+y^2T^2)$ and $d^6(1+y^{-6}T^6)$.
The first divisibility follows from $1+u^3=(1+u)(1-u+u^2)$
with $u=y^2T^2$, and the second from \eqref{factor}. This completes
the adjacent tests.

For even $n$, attach one more path vertex and use the odd case.
Follow any sequence of mutations on the original vertices. The
submatrix on these vertices evolves by \eqref{mut} independently of
the last row and column. Setting the last variable equal to $1$
therefore recovers every exchange in the smaller pattern. The
specialization is defined along the sequence, since the cluster
variables are subtraction-free rational expressions and are nonzero
at positive real inputs. The larger Laurent expansion specializes to
one for $f$ in the prescribed cluster.

Finally freeze $y$ in rank five. Along sequences avoiding $y$ the
same exchanges give Laurent expressions over $k[y^{\pm1}]$.
To see that these are over $k[y]$, start in any such chart with
its four variables independent and follow the sequence backwards.
At $y=0$ at least one term in each exchange numerator survives.
Each reduced exchange is birational, since its numerator is nonzero
and independent of the variable replaced. Consequently the initial
$a,b,c,d$ have order zero in $y$ in this chart. The initial expression
for $f$ has nonnegative order, so the same holds in the new chart.
In a Laurent polynomial the order in $y$ is its least $y$-exponent
after collecting terms, which proves the assertion.
\end{proof}

\section{Failure of positive spanning}\label{sec:span}
In this section the matrix is $B_K$ and all five variables are mutable.
Let $g$ be Laurent in the initial chart and its five neighbours.
We shall prove that nonnegativity in the $a$-neighbour forces
\begin{equation}\label{functional}
         [a^{-1}b^{-6}c^{-1}d^6y^{q-6}]\,g=0 ,
\end{equation}
where brackets extract the indicated Laurent coefficient.
For $f$ this coefficient is $1$ by \eqref{factor}.

\subsection{A bound on the support}
Project $g$ onto the affine lattice of exponents
\begin{equation}\label{slice}
 (2s+2j-1,-X,6s-6j-1,-Y,h-Ks-X),
 \qquad X+Y=2s,\quad s,j,X,Y,h\in\Z .
\end{equation}
These parameters are unique, since $X,Y$ give $s$, after which the
first and last coordinates give $j,h$. The coefficient in
\eqref{functional} has $(s,j,X,h)=(0,0,6,q)$.
Adding a column of $B_K$ changes the coordinates as follows,
by substitution in \eqref{slice}.
\begin{equation}\label{steps}
\begin{array}{c|rrrrr}
 &a&b&c&d&y\\ \hline
 \Delta s&0&1&0&-1&1\\
 \Delta j&0&0&0&0&1\\
 \Delta X&2&0&6&-2&-K\\
 \Delta h&-2&0&6&0&0
\end{array}
\end{equation}
Thus the projection preserves all six Laurent tests and any
nonnegativity in the $a$-neighbour. We replace $g$ by its projection.
If it is zero there is nothing to prove.

For each pair $(h,j)$ occurring in the support, let $A$ and $-m$
be the largest and smallest $s$ in that part of the support, and
write $W=A+m$. These numbers depend on $(h,j)$. On each $b$-line
and each $d$-line the pair is constant and a step changes $s$ by
one in absolute value. Hence \eqref{div} gives
\begin{equation}\label{xy}
                       X\leq W,\qquad Y\leq W .
\end{equation}
At the top $2A=X+Y\leq2W$, so $m\geq0$.

\begin{lemma}\label{width}
For $C=K/2$ every occupied pair satisfies $W<h/C$.
\end{lemma}
\begin{proof}
Choose an occupied pair maximizing $W-h/C$, and use its $W,A,m$
throughout the proof. Any term of height $h'$ then has
$X,Y\leq W+(h'-h)/C$ by \eqref{xy}.

Take a term at $s=-m$. On either the $a$-line or the $c$-line
through it, write $\Delta$ for the difference between the greatest and
least occupied $X$. Let $h_1,h_2$ be the heights at these two ends.
By \eqref{steps}, $h$ lies between them and $|h_1-h_2|=\Delta$.
Adding the largest $X$ and the $Y$ at the smallest $X$ gives
\[
 \Delta-2m\leq 2W+(h_1+h_2-2h)/C\leq 2W+\Delta/C .
\]
The lower bounds on the two widths are, respectively,
\[
              2(1+2m-2j),\qquad 6(1+6m+6j).
\]
Indeed the pole orders are the positive parts of the quantities
in parentheses and the steps in $X$ are $2$ and $6$.
Taking nine times the first bound plus the second eliminates $j$.
Since $C\geq11$, we get
\[
 \frac{10}{11}(24+72m)\leq 20(W+m),
 \qquad\text{hence}\qquad 12+25m\leq11W .
\]
In particular $W>0$, $m<11W/25$ and $A>14W/25$.

Take a term at $s=A$. Its $y$-line has constant $h$ but $j$ can
change. Maximality gives $X,Y\leq W$ everywhere on its support.
One step decreases $X$ by $K$ and increases $Y$ by $K+2$.
Thus the width in column steps is at most
\[
             \frac{W-X}{K}+\frac{W-Y}{K+2}\leq\frac{2m}{K}.
\]
The exponent of $y$ is $h-KA-X$. By \eqref{div} we have
$h\geq KA+X-2m/K$. Now $X\geq2A-W>3W/25$ and
$2m/K<W/25$. Thus $h>KA>KW/2=CW$.
The maximum of $W-h/C$ is negative, as required.
\end{proof}

\subsection{Symmetry at small heights}
Put $H=6K+22$, so $H/C\leq14$. Retain for the moment a fixed
occupied pair $(h,0)$ with $h\leq H$.

\begin{lemma}\label{low}
For this pair $m=0$ and $A\leq6$. The sum of its terms, divided
by $y^h/(ac)$, is a polynomial in $M$ of degree at most six.
\end{lemma}
\begin{proof}
At the ends of the $c$-line through a bottom term we now have
$X,Y<h_i/C$ by Lemma~\ref{width}, with $h_i$ the respective heights.
The same addition of endpoint bounds gives
\[
 (1-1/C)\Delta<2h/C+2m,\qquad
 \frac{10}{11}(6+36m)<28+2m .
\]
The second inequality uses $\Delta\geq6(1+6m)$. It fails for $m\geq1$.
Hence $W=A$ and at the top $X=Y=A$. Along the $y$-line through this
term the bounds are $X,Y<h/C\leq14$. Any nonzero step from
$(A,A)$ makes one of $X,Y$ at least $K$, since $A=W\geq0$.
This line has width zero. By \eqref{div},
\[
                   (K+1)A\leq h\leq6K+22<7(K+1).
\]

For $j=0$ the identity
\[
  \frac{y^h}{ac}z^{-X}w^{-Y}
     =a^{2s-1}b^{-X}c^{6s-1}d^{-Y}y^{h-Ks-X}
\]
follows from $X+Y=2s$. The normalized sum satisfies the two Laurent
tests replacing
$z$ by $(1+w^2)/z$ and $w$ by $(1+z^2)/w$, since this pair
$(h,0)$ is a union of full $b$- and $d$-lines. At $s=A$ the only
monomial is $(zw)^{-A}$. It occurs in $M^A$ with coefficient $1$,
and all other terms of $M^A$ have $0\leq s<A$, as is seen by
expanding $(T+T^{-1}+1/(zw))^A$. Subtract the appropriate multiple
of $M^A$. Both tests persist since the two substitutions fix $M$, as shown
in the proof of Proposition~\ref{member}.
If a nonzero remainder occurs, its minimum $s$ is still zero,
since \eqref{xy} applied to the remainder gives $m\geq0$ and
all its $s$ are nonnegative. Induction on the maximum $s$ finishes
the proof.
\end{proof}

\subsection{Two coefficients}
The simultaneous $a,c$ exponents $-1,-1$ in \eqref{slice} are
equivalent to $s=j=0$. Write this part of $g$ as
\[
       \frac{F(T,y)}{ac},\qquad
       F(T,y)=\sum_{h,r} u_{h,r} y^hT^r,\qquad r=-X .
\]
For $h\leq H$ the $s=0$ part of any nonnegative power of $M$ is the same power
of $T+T^{-1}$. Lemma~\ref{low} thus gives
\begin{equation}\label{sym}
       u_{h,r}=u_{h,-r},\qquad u_{h,r}=0\quad (|r|>6)
                        \qquad (h\leq H).
\end{equation}
For $h>H$, \eqref{xy} and $X+Y=0$ give $|r|\leq W<h/C$. Hence
each such term satisfies
\begin{equation}\label{tail}
                 h+r>H(1-1/C)\geq H-14=q+2 .
\end{equation}

By \eqref{four} and \eqref{div}, $F$ is divisible by
$1+y^{-6}T^6$ and $1+y^2T^2$ in $k[y^{\pm1},T^{\pm1}]$.
Indeed both exchanges preserve the other one of the two exponents
$-1,-1$. The substitution $b=Td/y$ is a Laurent change of variables,
and cancelling monomial factors leaves divisors independent of $d$.
Comparing the coefficients of $d^0$ gives divisibility in the stated ring.
For the first divisor, multiplication pairs each term with a translate
by $(-6,6)$ in $(h,r)$. Thus the alternating sum of coefficients
along each such line is zero, with the sign reversing at each step.

Let $t\leq q+2$. On the line through $(t,-4)$ all terms have
$h+r=t-4$, hence $h\leq H$ by \eqref{tail}. Only the consecutive
positions with $r=-4,2$ can contribute by \eqref{sym}. On the line
through $(t-6,-2)$ only $r=-2,4$ can contribute. Alternating sums
and symmetry give
\[
 u_{t,-4}=u_{t-6,2}=u_{t-6,-2}=u_{t-12,4}=u_{t-12,-4}.
\]
Iteration and finiteness of the support give $u_{t,-4}=0$.

In the $a$-neighbour the part with exponents $1,-1$ at $a',c$
is precisely
\[
 \frac{a'}{cd^2}\,G(T,y),\qquad
 G=\frac{F}{1+y^2T^2}=\sum_{h,r}v_{h,r}y^hT^r.
\]
Distinct $(h,r)$ give distinct Laurent monomials. If $g$ is Laurent
nonnegative in this neighbour then $v_{h,r}\in k_+$. Since
$u_{h,r}=v_{h,r}+v_{h-2,r-2}$, we obtain
\[
 0=u_{q-2,-8}=v_{q-2,-8}+v_{q-4,-10},\qquad
 0=u_{q+2,-4}=v_{q+2,-4}+v_{q,-6}.
\]
The first zero follows from \eqref{sym} and the second from the
recurrence. Consequently $u_{q,-6}=v_{q,-6}+v_{q-2,-8}=0$.
This is \eqref{functional}.

For comparison, the quotient of \eqref{factor} in this chart is
\[
 \frac{P(T,y)}{1+y^2T^2}
       =T^{-6}(1-y^2T^2+y^4T^4)(1+y^{-6}T^6).
\]
At $K=22$ it gives coefficient $-1$ at $a'b^{-4}c^{-1}d^2y^{136}$
in $f$, since $q=138$ and $y^{q+2}T^{-4}=y^{136}b^{-4}d^4$.

\begin{proof}[Proof of Theorem~\ref{thm:free}]
For rank five, \eqref{functional} vanishes on every element Laurent
nonnegative in the $a$-neighbour, whereas the element of
Proposition~\ref{member} has value $1$. For larger rank set all
$t_i$ with $i>0$ equal to $1$ in the initial chart. Each of the five
old exchanges specializes to the rank-five exchange by \eqref{ex}.
The five adjacent Laurent expressions thus specialize compatibly,
and nonnegative coefficients stay nonnegative. Composing this
specialization with the functional gives the same contradiction
to spanning, since $f$ is unchanged. Lemma~\ref{positive} concludes
the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:frozen}]
Every element over $k[y]$ passes the four tests at $a,b,c,d$ upon
inverting $y$. It also passes the fifth test in rank five, since
its initial powers of $y$ are nonnegative and $y=E_y/y'$.
Thus \eqref{functional} applies. If $g$ is Laurent nonnegative in
the $a$-neighbour, so is $y^i g$ for every $i\geq0$. The $k$-linear
functional therefore kills the entire $k[y]$-span of these elements.
It takes value $1$ on $f$ by \eqref{factor} and
Proposition~\ref{member}. Apply Lemma~\ref{positive}.
\end{proof}

The same example excludes a $k$-basis with nonnegative multiplication
constants containing all $y^i m$, where $i\geq0$ and $m$ is a cluster
monomial. Indeed the denominator-clearing argument of
Lemma~\ref{positive} then uses these products as its distinct monomials.

\section{Semifield coefficients}\label{sec:coeff}
\subsection{Normalized mutation}
A semifield $\PP$ is an abelian multiplicative group with a commutative,
associative operation $\oplus$ over which multiplication distributes.
Its group ring $k[\PP]$ uses ordinary addition. For a free abelian group
$\Z^s$ written multiplicatively with generators $z_1,\ldots,z_s$,
tropical addition is $z^u\oplus z^v=z^{\min(u,v)}$, with the minimum
taken coordinatewise. For $p_i=\prod_j z_j^{c_{ji}}$, adjoining
the rows $(c_{ji})$ to $B$ gives the geometric pattern with the $z_j$
invertible. Indeed the denominator $1\oplus p_i$ in the following
rule removes the coordinatewise minimum. For a frozen row $c$ and $j\ne i$, the exponent of its variable
in $p'_j$ is
\[
 c_j+c_i[b_{ij}]_+-b_{ij}\min(c_i,0)
  =c_j+[c_i]_+[b_{ij}]_+-[-c_i]_+[-b_{ij}]_+,
\]
as in \eqref{mut}.

We recall from \cite[\S\S2--3]{FZIV} the normalized exchange and
coefficient mutations. For current data $(x,p,B)$ put
$\widehat p_j=p_j\prod_l x_l^{b_{lj}}$. With $B'$ given by
\eqref{mut}, mutation in direction $i$ gives
\begin{equation}\label{normalized}
 x'_i=\frac{\prod_l x_l^{[-b_{li}]_+}}{x_i}
             \frac{1+\widehat p_i}{1\oplus p_i},\qquad
 p'_j=
 \begin{cases}
 p_i^{-1}& j=i,\\
 p_jp_i^{[b_{ij}]_+}(1\oplus p_i)^{-b_{ij}}&j\ne i .
 \end{cases}
\end{equation}
Here $x'_j=x_j$ for $j\ne i$. We write $\U(B,p;\PP)$ for the
intersection of all the resulting Laurent rings over $k[\PP]$.
The hatted quantities mutate using ordinary addition
\cite[Proposition~3.9]{FZIV}. More explicitly,
\begin{equation}\label{hatted}
 \widehat p'_i=\widehat p_i^{-1},\qquad
 \widehat p'_j=\widehat p_j\widehat p_i^{[b_{ij}]_+}
                      (1+\widehat p_i)^{-b_{ij}}\quad(j\ne i).
\end{equation}
Indeed for $l,j\ne i$ the change in $b_{lj}$ is
$b_{li}[b_{ij}]_++[-b_{li}]_+b_{ij}$. In $\widehat p'_j$
the second term cancels the monomial from $(x'_i)^{-b_{ij}}$
and the powers of $1\oplus p_i$ cancel as well. The first term
supplies the mutable part of $\widehat p_i^{[b_{ij}]_+}$.

\subsection{Extending the coefficient group}
We use a common coefficient group to compare Laurent rings before
taking their intersection. Related changes of coefficients appear
in Fraser's description of quasi-homomorphisms
\cite[Corollary~4.5 and Remark~4.8]{Fr} and in Qin's base change
results for upper cluster algebras \cite[Theorem~4.19]{Qin}.

The group of $\PP$ is torsion-free. If $u^d=1$ for $d>0$, multiplication
by $u$ fixes $1\oplus u\oplus\cdots\oplus u^{d-1}$, so cancellation
gives $u=1$. For the rest of this section we write coefficient groups additively
and denote the monomial of $v$ by $[v]$. The group ring of a torsion-free
abelian group is a domain, since the supports of any two elements
generate a finitely generated free abelian subgroup.

\begin{lemma}\label{cosets}
Suppose the coefficient group $P$ embeds into a torsion-free abelian
group $H$. For any pattern over $k[P]$ the canonical map identifies
\[
 k[H]\otimes_{k[P]}\U
       \ \cong\ \bigcap_t k[H][x_{1;t}^{\pm1},\ldots,x_{n;t}^{\pm1}]
\]
inside $\Frac(k[H])(x_1,\ldots,x_n)$, using the original cluster
variables under the embedding.
\end{lemma}
\begin{proof}
Choose representatives $S$ for $H/P$. The monomials $[s]$, $s\in S$,
are linearly independent over $\Frac(k[P])(x_1,\ldots,x_n)$.
In a finite relation clear denominators and compare each initial
monomial in the $x_i$. The terms from different representatives
have disjoint support in $H$. Thus in each chart the enlarged ring
is the direct sum $\bigoplus_{s\in S}[s]\mathcal L_t$. The
decomposition of an element in this sum is unique in the same
ambient vector space for all $t$. Taking the intersection gives
$\bigoplus_{s\in S}[s]\U$, as desired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coeff}]
Let $P$ denote the group of $\PP$ and let $Y:\Z^n\to P$ send
the standard vector $e_i$ to $p_i$ in additive notation. Set
\[
 L=\ker B\cap\ker Y,\qquad M_L=\Z^n/L .
\]
Write $\overline v=v+L$. We embed $M_L$ in $H=P\oplus\Z^n$ by
\begin{equation}\label{embed}
             \overline v\longmapsto (Yv,-Bv).
\end{equation}
Indeed $L$ is exactly the kernel before passing to the quotient.
In particular $L$ is saturated and $M_L$ is free of rank at most $n$.
Give $M_L$ the tropical addition of a chosen basis. Denote by
$\U_L$ the geometric upper cluster algebra with initial variables
$X_i$ and coefficients $\overline e_i$ in this group.

Embed $P$ in $H$ as the first summand. Over $k[H]$ make the substitution
$X_i\mapsto[(0,e_i)]x_i$. The $j$th hatted coefficient of the
geometric pattern maps to
\[
 [(Ye_j,-Be_j)]\,[(0,Be_j)]\prod_i x_i^{b_{ij}}
                   =[(p_j,0)]\prod_i x_i^{b_{ij}}.
\]
Consequently the hatted coefficients agree in all corresponding
charts by \eqref{hatted}. The ratio of corresponding cluster variables
is a group monomial. This holds initially, and in \eqref{normalized}
the factors $1+\widehat p_i$ agree. Each denominator $1\oplus p_i$
is computed in its own semifield before embedding and gives a group
monomial. All other factors are Laurent monomials in the preceding cluster. This proves the
assertion by induction.

The enlarged Laurent rings now coincide chart by chart.
Lemma~\ref{cosets} gives an isomorphism of $k[H]$-algebras
\[
  k[H]\otimes_{k[M_L]}\U_L
       \ \cong\ k[H]\otimes_{k[P]}\U(B,p;\PP).
\]
Tensor this isomorphism along the projection $H\to P$. The projection
is the identity on $P$ and sends $\overline v$ in \eqref{embed} to
$Yv$. Associativity of tensor products gives
\begin{equation}\label{change}
     k[P]\otimes_{k[M_L]}\U_L\ \cong\ \U(B,p;\PP).
\end{equation}
In particular the projection is applied to an isomorphism already
obtained after taking the two intersections.

A strongly positive basis of $\U_L$ gives a basis of the left side
of \eqref{change} with nonnegative multiplication constants, since
the map on coefficients sends monomials to monomials. Every target
cluster monomial differs from an image basis element by a group
monomial. To normalize them simultaneously, suppose two target
cluster monomials satisfy $m=[v]m'$. Express both by subtraction-free
rational expressions and clear denominators. The resulting polynomial
identity has coefficients in $\N[P]$ since $k$ has characteristic zero.
Evaluate it in $\PP$ using $\oplus$ for addition and putting all
initial variables equal to $1$. Both denominators evaluate to elements of the multiplicative group
and can be cancelled. Every cluster variable evaluates to $1$ by
\eqref{normalized}. Hence $v=0$ in additive notation. Each relevant
orbit thus contains a unique cluster monomial. Rescale the corresponding
basis elements to these monomials. The new structure constants are
the old ones times group monomials and remain nonnegative.

Finally any saturated $L\subseteq\ker_{\Z}B$ occurs for this geometric
system, since the map $v\mapsto\overline v$ has kernel $L$. Thus
existence for all systems of lattice $L$ implies existence for this
one, and \eqref{change} proves the converse. Taking all $L$ proves
the first assertion. For $L=0$ use the standard basis of $\Z^n$.
\end{proof}

\section{Rank two and further questions}\label{sec:questions}
\begin{proposition}\label{two}
Every rank-two upper cluster algebra with semifield coefficients
has a strongly positive basis over $k[\PP]$.
\end{proposition}
\begin{proof}
For the ordinary algebra this is \cite[Theorem~1.1$(1')$]{Tang}.
We check the equality $\A=\U$ over the given coefficient ring
$R=k[\PP]$. Suppose first $B\ne0$. Both off-diagonal entries are
nonzero. The two exchanges have the form
$x_i x_i'=\alpha_i+\beta_i x_j^{d_i}$, $j\ne i$, with
$d_i>0$ and $\alpha_i,\beta_i$ group monomials.
For $g\in\U$, the coefficient of $x_i^{-r}$ for $r>0$ in its
initial expansion is divisible by $(\alpha_i+\beta_i x_j^{d_i})^r$
in $R[x_j^{\pm1}]$, by substitution for $x_i$. Thus $g$ belongs
to $\A[x_j^{-1}]$ for both $j$. Also $(x_1,x_2)=\A$, since this
ideal contains the unit $\alpha_1$. Choose $s,t>0$ with
$x_1^s g,x_2^t g\in\A$. Expanding a representation of $1$ in
$(x_1,x_2)$ to the power $s+t-1$ gives $1\in(x_1^s,x_2^t)$.
Hence $g\in\A$. The other inclusion is the Laurent phenomenon.

If $B=0$, the choices at position $i$ are $x_i$ and $c_i/x_i$
with $c_i=(1+p_i)/(1\oplus p_i)$. The positions mutate independently,
and $(1+p_i^{-1})/(1\oplus p_i^{-1})=c_i$.
For each exponent vector
$u\in\Z^2$ mutate precisely the positions with $u_i<0$.
Distinct exponents remain distinct under these sign changes, so
the coefficient of $x^u$ in any upper element is divisible in $R$
by $\prod_i c_i^{[-u_i]_+}$. Consequently the monomials
$\prod_i x_i^{[u_i]_+}(c_i/x_i)^{[-u_i]_+}$ span $\U$.
Each is a cluster monomial by independence of the two choices.
They are linearly independent by their distinct initial exponents. Products
reduce by cancelling opposite choices at a cost of $c_i\in R_+$
per pair, giving the required basis.
\end{proof}

\pagebreak[3]
The lattice in Theorem~\ref{thm:coeff} distinguishes the rank-five
example from the principal-coefficient system on the same matrix.
For the former it is $\Z(3,6,1,6,0)^t$, since the generator
in Section~\ref{sec:element} is primitive. For the latter it is zero.

\begin{question}
Does there exist a rank-three upper cluster algebra with semifield
coefficients and no strongly positive basis?
\end{question}
\begin{question}
Does there exist a coefficient-free upper cluster algebra of rank four
without a strongly positive basis?
\end{question}
\begin{question}
Does there exist an upper cluster algebra with principal coefficients
and no strongly positive basis?
\end{question}
\begin{question}
What necessary and sufficient condition on the initial seed and its coefficient
ring characterizes upper cluster algebras admitting a strongly positive basis?
\end{question}

\end{document}